\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.90in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{shapes.geometric,arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\fl}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\nf}{n_{\mathrm f}}

\tikzset{
  fc/.style={font=\small, align=center},
  proc/.style={fc, rectangle, draw, rounded corners=2pt, minimum height=8mm, inner sep=4pt},
  dec/.style={fc, diamond, draw, aspect=2.4, inner sep=1.5pt},
  term/.style={fc, rectangle, draw, rounded corners=4mm, minimum height=8mm, inner sep=5pt},
  arr/.style={-{Stealth[length=2mm]}, semithick}
}

\hypersetup{
  pdfauthor={Robert Hildebrand},
  pdftitle={Lot streaming in a 1+m hybrid flow shop: convexity, integer deadlines, and the complexity of multiple products},
  pdfkeywords={lot streaming, hybrid flow shops, scheduling, makespan, computational complexity}
}
\begin{document}
\begin{center}
{\LARGE\bfseries Lot streaming in a $1+m$ hybrid flow shop:\\[3pt]
convexity, integer deadlines, and the complexity\\[3pt]
of multiple products\par}
\vspace{10pt}
{\large Robert Hildebrand\par}
\vspace{3pt}
{\small Grado Department of Industrial and Systems Engineering, Virginia Tech\\
\href{mailto:rhil@vt.edu}{\texttt{rhil@vt.edu}}\par}
\vspace{6pt}
{\small December 18, 2026\par}
\end{center}

\begin{abstract}
How many items can reach a deadline? Grouping the final sublots by machine
gives a capacity bound that a cyclic assignment attains. For one product and real
sizes this yields a closed form and proves the convexity conjecture of Singh,
Sarin and Cheng \cite{SSC24}. For integer sizes, a single backward pass tests a
deadline for \emph{all} allowed sublot counts. We prove unimodality of the
padded objective and obtain an exact $O(N\log(1+aU))$ algorithm in integer
operations for $N=\min\{U,\bar n\}$ and $p=a/D$, $t=b/D$. The additive
integrality gap is strictly less than $p$, with best possible universal
coefficient. For several products, even real splitting leaves the problem
NP-hard on two second-stage machines and strongly NP-hard when their number
is part of the input.
\end{abstract}

\section{Introduction}

A lot of $U$ identical items is processed first on a single machine (stage~1, one time unit per
item) and then on one of $m$ identical parallel machines (stage~2, $p$ time units per item). The
lot may be split into sublots. After a sublot finishes on the stage-1 machine a removal time $t$
is incurred, and the sublot is then available for stage~2, where it is processed without
interruption on one machine. The decisions are the number of sublots, their sizes, and their
stage-2 machines; the objective is the makespan. An instance consists of the four numbers
$(U,m,p,t)$, possibly with a cap $\bar n$ on the number of sublots.

\paragraph{What improves on prior work?}
Singh, Sarin and Cheng \cite{SSC24} show that for a fixed number $n$ of sublots and real-valued sizes,
the optimal sizes solve a linear recurrence and the sublots rotate over the machines
(their Theorem~1). They find the best $n$ by a linear search, state as a conjecture that the
makespan is convex in $n$, and handle integer sizes by a branch-and-bound heuristic. The
case $m=2$ is in~\cite{CSS16}.

We prove their convexity conjecture on the no-wait range and give a
stopping rule. For real sizes, each additional count costs a constant
number of arithmetic operations. For integer sizes, we replace the
heuristic with an exact algorithm. A single deadline test covers every
allowed count, so we can certify optimality by showing that a schedule
fits and that one tick less is impossible. For example, with
$(U,m,p,t)=(1000,5,5,0.2)$ and at most 500 sublots, the heuristic in
\cite{SSC24} stopped at 1051.2. We certify 1037.6 using 163 sublots.

On the 90 integer instances of~\cite{SSC24}, the median solve time was
$17.7$ microseconds. Sharing the search across counts gave a median
$2.31\times$ speedup over our own count-by-count exact implementation
(Section~\ref{sec:num}). We compare solution quality with the published
heuristic and measure running times locally. In a separate Gurobi
experiment with a ten-second limit per run, the strengthened tail
model proved 50 optima, the most of the four formulations. Algorithm~2 took less than one millisecond per instance on all 90 (Section~\ref{sec:gurobi}).

\paragraph{Prior work and scope.}
There are three distinct precedents. Liu~\cite{Liu08} studied the reverse
machine layout. Zhang, Liu and Linn~\cite{ZLL} treated integer sizes in
that layout, solving an equal-size variant and developing heuristics for
general sizes. Alfieri, Glass and van de Velde~\cite{AGV} gave a cubic
dynamic program for discrete two-machine streaming with attached setups.
These results make it important to specify both the placement of the setup
and the number of parallel machines. Here the single first machine pays
$t$ on every sublot, and the second stage can have any number of identical
machines. The contribution for real sizes is the proof over arbitrary
assignments, the convexity result and the quantitative bounds. For integers
it is the exact deadline test with free sizes and free assignments.

Cheng and Sarin~\cite{CS13} already considered multiple lots in a $1+2$
shop and developed mathematical programming heuristics. The result in
Section~\ref{sec:map} concerns the restrictive case of one unit per product,
one common removal time and arbitrary real splitting. We found no earlier
proof for these precise restrictions in the literature reviewed. This
assessment is limited by access to some abstracts and by the range of
terminology used for splitting and batching.

\begin{figure}[tp]
\centering
\includegraphics[width=\textwidth]{lot_streaming_schedules.pdf}
\caption{An example with $U=50$ items, $m=3$ machines, $p=2$ and $t=2$; sublots are numbered in
the order in which stage~1 processes them. (a) The optimal schedule with real-valued sizes
(Theorem~\ref{thm:fixedn}) uses $\nf=7$ sublots, rotates over the machines, and has makespan $65.1$.
(b) An optimal schedule with integer sizes has sizes $15,13,9,7,4,2$ and makespan
$66.0$, within $p$ of (a) as Theorem~\ref{thm:gap} guarantees. (c) Optimal makespan for each number
of sublots: $M_n$ for real sizes, defined up to $\nf$, and $U+kt+\eta_k$ for integer sizes.}
\label{fig:example}
\end{figure}

Figure~\ref{fig:example} shows what optimal schedules look like on a small example.

\paragraph{Results.} Write $M_n$ for the optimal makespan with exactly $n$ sublots and real sizes.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{A window inequality} (Lemma~\ref{lem:window}) bounds what the last $i$ sublots can
hold in any schedule. It yields the lower bound and the optimal schedule of \cite{SSC24}, Theorem~1,
for all assignments at once (Theorem~\ref{thm:fixedn}).
\item \emph{Closed form.} With $\alpha_0=1$, $\alpha_i=\frac1p\sum_{j=\max(0,i-m)}^{i-1}\alpha_j$ and
$P_n=\sum_{i=1}^{n}\alpha_i$,
\[
M_n = U+nt+y_n,\qquad y_1=pU,\qquad y_{n+1}=\frac{P_n}{P_{n+1}}\,(y_n-t),
\]
and the no-wait formula applies exactly when $y_n\ge 0$ (Proposition~\ref{prop:rec}).
\item \emph{Convexity and the optimal number of sublots.} $M_n$ is nonincreasing and convex on the
range of the no-wait formula $\{1,\dots,\nf\}$, and $M_{\nf}$ is the optimum over all schedules
(Theorem~\ref{thm:convex}). This settles the conjecture of \cite{SSC24} and gives a stopping rule for their linear
search by computing $\nf$.
\item \emph{Integer sizes.} One backward pass tests all permitted counts at a
fixed deadline. The padded objective is unimodal (Theorem~\ref{thm:deadline}),
and a single bisection finds the optimum.
\item \emph{Integrality gap.} The integer optimum differs from the continuous optimum by less than $p$,
the stage-2 time of one item, and one pass gives a schedule within $p$ of optimal
(Theorem~\ref{thm:gap}).
\item \emph{How many sublots.} Bounds on $\nf$ and on the loss from using only $n$ sublots in each
of the regimes $m>p$, $m=p$, $m<p$; for $p\ne m$, $O(m\log(1/\varepsilon))$ sublots give a
$(1+\varepsilon)$-approximation (Proposition~\ref{prop:count}).
\item \emph{Where hardness begins.} With several products that differ in stage-2 time and integer
sublots, the problem is NP-hard for $m=2$ and strongly NP-hard for general $m$
(Theorem~\ref{prop:hard}). The same hardness holds for real sizes, and the structure of the
single-lot optimum no longer holds. Section~\ref{sec:map} collects what is known and what is open.
\item \emph{Certificates.} Section~\ref{sec:num} gives exact checks for the
90 published parameter combinations, with and without the published cap.
\end{enumerate}
Section~\ref{sec:formal} connects the proofs to the Lean development.

\section{Model and notation}\label{sec:model}

Fix a schedule with $n$ sublots. We index sublots \emph{from the end}: sublot~1 is the last one
processed in stage~1, sublot~$n$ the first. Let $s_i\ge 0$ be the size of sublot~$i$, so
$\sum_i s_i=U$, and let $S_i=s_1+\dots+s_i$ with $S_0=0$. Stage~1 may be assumed to run without
idle time (removing idle time only makes sublots available earlier), so it ends at
\[
T=U+nt ,
\]
and sublot~$i$ becomes available for stage~2 at time $a_i=T-\sum_{j<i}(s_j+t)$. Let $M$ be the
makespan. We call
\[
y=M-T\ \ (\ge 0)\qquad\text{and}\qquad W_i=M-a_i=y+S_{i-1}+(i-1)t
\]
the \emph{tail} and the \emph{window} of sublot~$i$: all stage-2 processing of sublot~$i$ lies in
the last $W_i$ time units before $M$. Note $0\le W_1\le W_2\le\dots\le W_n$.

Throughout, $p>0$, $t>0$ and $m\ge 1$. Define
\begin{equation}\label{eq:alpha}
\alpha_0=1,\qquad \alpha_i=\frac1p\sum_{j=\max(0,\,i-m)}^{i-1}\alpha_j\ \ (i\ge1),\qquad
P_n=\sum_{i=1}^{n}\alpha_i,\qquad Q_n=\sum_{i=1}^{n-1}P_i ,
\end{equation}
so $P_0=Q_1=0$. For $n\le m$ one has $1+P_n=\rho^{\,n}$ with $\rho=(p+1)/p$.

\paragraph{Why loads suffice.}
For a given stage-1 order, pack each machine backward from the deadline,
placing the latest release last. A sublot starts at the deadline less the
processing of its machine suffix. Thus every suffix fitting its release
window suffices. Necessity holds even for a different processing order,
since the jobs in the suffix are disjoint and all released no earlier than
the first release in that suffix. This equivalence is proved in
\texttt{Temporal.suffix} using explicit start times.

\section{A fixed number of sublots}

\begin{lemma}[Window inequality]\label{lem:window}
In every schedule with $n$ sublots, for every $1\le i\le n$,
\[
p\,S_i\ \le\ \sum_{l=\max(1,\,i-m+1)}^{i} W_l .
\]
\end{lemma}
\begin{proof}
Consider the sublots $1,\dots,i$ and group them by stage-2 machine. On a machine that receives at
least one of them, let $l$ be the largest index it receives. Every sublot of the group on this
machine has index at most $l$, hence becomes available no earlier than $a_l$, so all of their
processing lies in an interval of length $W_l$; their total size is therefore at most $W_l/p$.
Summing over machines, $pS_i\le\sum_{l\in L}W_l$, where $L\subseteq\{1,\dots,i\}$ has at most
$\min(i,m)$ elements. Since the $W_l$ are nonnegative and nondecreasing, the sum is at most that
of the $\min(i,m)$ largest windows.
\end{proof}

\begin{lemma}\label{lem:sigma}
For $y\in\mathbb R$ define $\sigma_0(y)=0$ and, for $i\ge1$,
$p\,\sigma_i(y)=\sum_{l=\max(1,i-m+1)}^{i}\bigl(y+\sigma_{l-1}(y)+(l-1)t\bigr)$. Then
\[
\sigma_i(y)-\sigma_{i-1}(y)=\alpha_i\,y+t\,P_{i-1}\qquad\text{and}\qquad \sigma_n(y)=P_n\,y+t\,Q_n .
\]
\end{lemma}
\begin{proof}
Let $d_i=\sigma_i-\sigma_{i-1}$ and $w_l=y+\sigma_{l-1}+(l-1)t$. Subtracting consecutive defining
equations gives $p\,d_i=w_i-w_{i-m}$ for $i>m$ and $p\,d_i=w_i$ for $i\le m$. Put $u_0=y$ and
$u_j=d_j+t$ for $j\ge1$; then $w_i=\sum_{j=0}^{i-1}u_j$, and in both cases
\[
u_i=t+\frac1p\sum_{j=\max(0,i-m)}^{i-1}u_j\qquad(i\ge1).
\]
This is a linear, shift-invariant recurrence driven by the input $y$ at index $0$ and $t$ at every
index $k\ge1$. Its response to a unit input at index $0$ is $(\alpha_i)$, and to a unit input at
index $k$ it is $(\alpha_{i-k})_{i\ge k}$. By superposition,
$u_i=\alpha_i y+t\sum_{k=1}^{i}\alpha_{i-k}=\alpha_i y+t\,(1+P_{i-1})$, which is the first claim.
Summing over $i$ gives the second.
\end{proof}

\begin{theorem}[Fixed $n$, real sizes]\label{thm:fixedn}
Let $y_n=(U-tQ_n)/P_n$ and $M_n=U+nt+y_n$.
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=1pt]
\item Every schedule with $n$ sublots, under any assignment of sublots to machines, has makespan
at least $M_n$.
\item If $y_n\ge0$, the sizes $s_i=\alpha_i\,y_n+t\,P_{i-1}$ with sublot $i$ on machine
$((i-1)\bmod m)+1$ and every sublot started on arrival form a schedule with makespan $M_n$. In it
no sublot waits, and no machine is idle between its first sublot and $M_n$.
\item These sizes satisfy $p\,s_1=y_n$, $s_i=\rho\,s_{i-1}+t/p$ for $2\le i\le\min(m,n)$ and
$s_i=(s_{i-1}+\dots+s_{i-m})/p+mt/p$ for $i>m$, which are the equations of \cite{SSC24}, Theorem~1.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $y$ be the tail of the schedule. We show $S_i\le\sigma_i(y)$ by induction on $i$. If
$S_{l-1}\le\sigma_{l-1}(y)$ for all $l\le i$, then $W_l\le y+\sigma_{l-1}(y)+(l-1)t$, and
Lemma~\ref{lem:window} gives $pS_i\le p\,\sigma_i(y)$. Hence $U=S_n\le\sigma_n(y)=P_ny+tQ_n$ by
Lemma~\ref{lem:sigma}, and since $P_n>0$ this is $y\ge y_n$.

(b) The sizes are nonnegative and sum to $\sigma_n(y_n)=U$. With $M=T+y_n$ the windows are
$w_i=y_n+\sigma_{i-1}+(i-1)t$, and from the proof of Lemma~\ref{lem:sigma}, $p\,s_i=w_i$ for
$i\le m$ and $p\,s_i=w_i-w_{i-m}$ for $i>m$. So sublot $i$, started on arrival, ends exactly when
sublot $i-m$ (the next one on the same machine) arrives, or at time $M$ if $i\le m$.

(c) For $i\le m$, $p(s_i-s_{i-1})=w_i-w_{i-1}=s_{i-1}+t$. For $i>m$,
$p\,s_i=w_i-w_{i-m}=\sum_{j=i-m}^{i-1}(s_j+t)$.
\end{proof}

\begin{remark}
Part (a) needs no assumption on $y_n$; when $y_n<0$ it is weaker than the trivial bound $M\ge T$,
and the equations of part (c) then have a negative solution. Theorem~1 of \cite{SSC24} is stated without
the hypothesis $y_n\ge0$ (equivalently $s_1\ge0$), which it requires.
\end{remark}

\section{The number of sublots}

\begin{proposition}\label{prop:rec}
For all $n\ge1$,
\[
y_1=pU,\qquad y_{n+1}=\frac{P_n}{P_{n+1}}\,(y_n-t),\qquad
M_{n+1}-M_n=\frac{\alpha_{n+1}}{P_{n+1}}\,(t-y_n).
\]
Consequently there is a largest $n$ with $y_n\ge0$, denoted $\nf$; one has $\nf\le 1+pU/t$,
$y_n\ge t$ for $n<\nf$, $0\le y_{\nf}<t$, and $y_n<0$ for $n>\nf$. Moreover
$M_1>M_2>\dots>M_{\nf-1}\ge M_{\nf}$, with equality in the last step only if $y_{\nf}=0$.
\end{proposition}
\begin{proof}
$P_1=1/p$ and $Q_1=0$ give $y_1=pU$. Since $Q_{n+1}=Q_n+P_n$ and $U-tQ_n=P_ny_n$, we get
$P_{n+1}y_{n+1}=P_n(y_n-t)$. Then
$M_{n+1}-M_n=t+y_{n+1}-y_n=(t-y_n)(1-P_n/P_{n+1})$. The recursion shows $y_{n+1}\ge0$ if and only
if $y_n\ge t$, and $y_{n+1}\le y_n-t$ whenever $y_n\ge t$, which gives the statements about $\nf$.
For $n<\nf$ we have $y_n\ge t$, so $M_{n+1}\le M_n$, with equality only if $y_n=t$, that is
$y_{n+1}=0$, which forces $n+1=\nf$.
\end{proof}

In words, another sublot preserves the no-wait formula, and does not hurt, exactly when the stage-2 time $p\,s_1$ of
the current last sublot is at least the removal time $t$.

\begin{lemma}[Log-concavity]\label{lem:logc}
$P_{n-1}P_{n+1}\le P_n^{2}$ for all $n\ge2$.
\end{lemma}
\begin{proof}
Let $r_n=P_n/P_{n-1}$ for $n\ge2$; we show $r_{n+1}\le r_n$ by strong induction on $n$.
\emph{Case $n<m$.} Then $P_k=\rho^{k}-1$ for $k\le n+1$ and
$r_k=\rho+(\rho-1)/(\rho^{k-1}-1)$ is decreasing in $k$.
\emph{Case $n\ge m$.} For $k>m$, \eqref{eq:alpha} reads $\alpha_k=(P_{k-1}-P_{k-1-m})/p$, so
\[
r_{n+1}=1+\frac{\alpha_{n+1}}{P_n}=1+\frac1p\Bigl(1-\frac{P_{n-m}}{P_n}\Bigr).
\]
If $n=m$ this equals $\rho$, while $r_m=\rho+(\rho-1)/(\rho^{m-1}-1)>\rho$. If $n\ge m+1$ the same
formula holds for $r_n$, and $r_{n+1}\le r_n$ is equivalent to
$P_{n-m}/P_n\ge P_{n-m-1}/P_{n-1}$. For $n=m+1$ the right side is $0$. For $n\ge m+2$ it is
equivalent to $r_{n-m}\ge r_n$, which holds by the induction hypothesis.
\end{proof}

\begin{theorem}[Convexity; optimal number of sublots]\label{thm:convex}
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=1pt]
\item $M_{n-1}-M_n\ \ge\ M_n-M_{n+1}\ \ge 0$ for $2\le n\le\nf-1$. Thus $n\mapsto M_n$ is convex and
nonincreasing on $\{1,\dots,\nf\}$.
\item The minimum makespan over all schedules with real sublot sizes and at most $\bar n$ sublots is
$M_{\min(\bar n,\nf)}$. In particular $M_{\nf}$ is optimal over all numbers of sublots.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $D_n=M_n-M_{n+1}=\frac{\alpha_{n+1}}{P_{n+1}}(y_n-t)$, which is nonnegative for
$n\le\nf-1$. For $2\le n\le\nf-1$, Proposition~\ref{prop:rec} gives
$y_n-t=\frac{P_{n-1}}{P_n}(y_{n-1}-t)-t\le\frac{P_{n-1}}{P_n}(y_{n-1}-t)$ with $y_{n-1}-t\ge0$, so
\[
D_n\le\frac{\alpha_{n+1}P_{n-1}}{P_{n+1}P_n}\,(y_{n-1}-t),\qquad
D_{n-1}=\frac{\alpha_n}{P_n}\,(y_{n-1}-t).
\]
It remains to see $\alpha_{n+1}P_{n-1}\le\alpha_nP_{n+1}$. By Lemma~\ref{lem:logc},
$\alpha_{n+1}P_{n-1}=P_{n+1}P_{n-1}-P_nP_{n-1}\le P_n^2-P_nP_{n-1}=\alpha_nP_n\le\alpha_nP_{n+1}$.

(b) By Theorem~\ref{thm:fixedn} the best schedule with exactly $n\le\nf$ sublots has makespan
$M_n$, and these values are nonincreasing in $n$. A schedule with $n>\nf$ sublots has makespan at
least $U+nt\ge U+(\nf+1)t>U+\nf t+y_{\nf}=M_{\nf}$, because $y_{\nf}<t$.
\end{proof}

\begin{corollary}[All slot counts]
If zero sizes are allowed and each slot incurs $t$, the exact value for every $n\ge1$ is
$U+nt+\max\{0,y_n\}$. This sequence is convex on all positive integers.
\end{corollary}
\begin{proof}
For $n>\nf$, $T=U+nt>M_{\nf}$. Insert $n-\nf$ zero slots at the
\emph{end} of stage~1 of an optimal $\nf$-slot schedule. Positive releases
are unchanged and the zero jobs finish by $T$, the trivial lower bound.
At the join, the first new increment is $t-y_{\nf}\in(0,t]$, between
the previous nonpositive increments and all subsequent increments $t$.
\end{proof}

\paragraph{Algorithm 1 (continuous sizes).} Compute $\alpha_n$, $P_n$ and $y_n$ for $n=1,2,\dots$
by \eqref{eq:alpha} and Proposition~\ref{prop:rec}, keeping the running sum of the last $m$ values
of $\alpha$, and stop at the first $n$ with $y_n<t$ or $n=\bar n$. This takes $O(\min(\bar n,\nf))$
arithmetic operations and no matrix computations. Figure~\ref{fig:alg1} shows the flow.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm and 12mm]
\node[term] (s) {input $U,m,p,t,\bar n$};
\node[proc, below=of s] (i) {$n\gets1$,\ \ $y\gets pU$,\ \ $P\gets 1/p$};
\node[dec, below=of i] (d) {$y\ge t$ and $n<\bar n$?};
\node[proc, right=of d] (u) {$P'\gets P+\alpha_{n+1}$\\ $y\gets (P/P')(y-t)$\\ $P\gets P'$,\ $n\gets n+1$};
\node[term, below=of d] (o) {output $n$,\ \ $M=U+nt+y$,\\ sizes $s_i=\alpha_iy+tP_{i-1}$};
\draw[arr] (s)--(i); \draw[arr] (i)--(d);
\draw[arr] (d)--node[above,font=\small]{yes}(u);
\draw[arr] (u.north) |- ([yshift=3.5mm]d.north) -- (d.north);
\draw[arr] (d)--node[right,font=\small]{no}(o);
\end{tikzpicture}
\caption{Algorithm 1: optimal number of sublots and sizes for real-valued sublots.}\label{fig:alg1}
\end{figure}

\subsection*{How many sublots are needed}

The range of the no-wait formula can be long, but most of the benefit comes from the first few rotations of the
machines.

\begin{proposition}[Bounds by machine rotations]\label{prop:count}
Let $1\le n\le f\le\nf$. Then $0\le M_n-M_f\le y_n\le U/P_n$.
For every integer $k\ge0$ the following bounds hold.
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=2pt]
\item If $m>p$ and $1+km\le n$, then
$M_n-M_f\le pU(p/m)^k$. If $1+km<f$, then $t(m/p)^k\le pU$.
\item If $m=p$, then $M_n-M_f\le pU/n$ and $f(f-1)t\le2pU$.
\item If $m<p$ and $km\le n$, then $M_n-M_f\le pU(m/p)^k$.
\end{enumerate}
\end{proposition}
\begin{proof}
Monotonicity and $M_f\ge U+nt$ give the first bounds. Summing
\eqref{eq:alpha}, or differencing at consecutive indices, gives
\[
 pP_n=\sum_{j=\max(0,n-m)}^{n-1}(1+P_j),
 \qquad pP_{n+m}\ge m(1+P_n).
\]
For (a), start at $pP_1=1$ and iterate the second inequality to get
$pP_{1+km}\ge(m/p)^k$. When $1+km<f$ use $y_{1+km}\ge t$.
For (b), $pP_n\ge n$ for $n\le m$ and the block inequality propagates
this estimate. Summing gives $2pQ_f\ge f(f-1)$.

For (c) put $L=m/(p-m)$. The first identity implies
$pP_n\le m(1+P_n)$, hence $P_n\le L$. Subtracting the block inequality
from $pL=m(1+L)$ yields
\[
 L-P_{n+m}\le(m/p)(L-P_n),\qquad L-P_n\le L(m/p)^k
 \quad(km\le n).
\]
As $Q_f-Q_n\le(f-n)P_f$, the two identities for $U$ give
\[
 P_f(M_n-M_f)\le(P_f-P_n)y_n.
\]
Now $(P_f-P_n)/P_f\le(L-P_n)/L$, and $y_n\le pU$. This gives the
claim without a prefactor diverging at $p=m$.
\end{proof}

To reach relative error $\varepsilon$, stop at the optimum if it comes
first. Otherwise it suffices to make the appropriate bound at most
$\varepsilon U$. For $p\ne m$ use the first $k\ge0$ with
$p\min\{m/p,p/m\}^k\le\varepsilon$. For $p=m$ use $n\ge p/\varepsilon$.
The constants in the logarithmic count depend on the distance of $m/p$
from one.

\begin{remark}
In the arithmetic model, $\nf$ and $M_{\nf}$ can be found with a number of operations polynomial in
$m$ and $\log(pU/t)$: the predicate $tQ_n\le U$ is monotone in $n$, and $(P_n,Q_n)$ can be
evaluated through powers of the $(m+2)$-dimensional companion matrix of the recurrence. For rational data the numbers
involved can have order $n$ digits, so this is not a polynomial bound in the bit model when
$\nf$ is large; Proposition~\ref{prop:count} is the substitute there.
\end{remark}

\section{Integer sublot sizes}

Now the sizes must be positive integers. The window inequality survives with floors, and unlike
in most rounding arguments nothing is lost.

For $y\ge0$ define $\gamma_0(y)=0$ and
\begin{equation}\label{eq:gamma}
\gamma_i(y)=\sum_{l=\max(1,\,i-m+1)}^{i}\fl{\frac{y+\gamma_{l-1}(y)+(l-1)t}{p}}\qquad(i\ge1).
\end{equation}
Write $w_l=y+\gamma_{l-1}(y)+(l-1)t$. By induction $\gamma_i$ is integer valued, nondecreasing in $i$
and in $y$, and right-continuous in $y$; also
$\gamma_i-\gamma_{i-1}=\fl{w_i/p}-\fl{w_{i-m}/p}$, with the convention $\fl{w_l/p}=0$ for $l\le0$.

\begin{theorem}\label{thm:int}
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=1pt]
\item In every schedule with $n$ sublots of nonnegative integer sizes and tail $y$, under any
assignment, $S_i\le\gamma_i(y)$ for all $i$. In particular $U\le\gamma_n(y)$.
\item If $y\ge0$ and $\gamma_n(y)\ge U$, there is a schedule with positive integer sizes, at most
$n$ sublots, and makespan at most $U+nt+y$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) In the proof of Lemma~\ref{lem:window} the sublots of a machine now consist of whole items of
length $p$, so their number is at most $\fl{W_l/p}$. Hence
$S_i\le\sum_{l=\max(1,i-m+1)}^{i}\fl{W_l/p}$, and the induction of Theorem~\ref{thm:fixedn}(a)
applies verbatim because the floor is nondecreasing.

(b) Let $k\le n$ be the least index with $\gamma_k(y)\ge U$. Take $k$ sublots with
$s_i=\gamma_i-\gamma_{i-1}\ge0$ for $i<k$ and $s_k=U-\gamma_{k-1}\ge1$, and let $M=U+kt+y$. Then
$S_{i-1}=\gamma_{i-1}$ and $W_i=w_i$ for $i\le k$. Put sublot $i$ on machine $((i-1)\bmod m)+1$ and
let each machine process its sublots consecutively, in order of arrival, finishing at $M$. The
items on the machine of sublot $i$ that belong to sublots $i,i-m,i-2m,\dots$ number
$\sum_{q\ge0}s_{i-qm}\le\fl{w_i/p}$ by telescoping, so sublot $i$ starts no earlier than
$M-w_i=a_i$. The schedule is feasible. Deleting sublots of size zero makes the remaining
later sublots available earlier and leaves the stage-2 schedule feasible with the same makespan.
\end{proof}

\begin{corollary}\label{cor:int}
Let $\eta_k=\min\{y\ge0:\gamma_k(y)\ge U\}$. The optimal makespan with positive integer sublot
sizes and at most $\bar n$ sublots is
\[
M^{\mathrm{int}}=\min_{1\le k\le\bar n}\bigl(U+kt+\eta_k\bigr).
\]
If $p=a/D$ and $t=b/D$ with positive integers $a,b,D$, then every $\eta_k$ is a multiple of $1/D$
in $[0,pU]$.
\end{corollary}
\begin{proof}
The minimum defining $\eta_k$ exists because $\gamma_k$ is nondecreasing and right-continuous and
$\gamma_k(pU)\ge\gamma_1(pU)=U$. An optimal schedule has some number $k\le\bar n$ of sublots, and
its tail is at least $\eta_k$ by Theorem~\ref{thm:int}(a); conversely Theorem~\ref{thm:int}(b)
gives a schedule of makespan at most $U+kt+\eta_k$ for each $k$. For rational data, $\gamma_k$ can
only change at a $y$ for which some $(y+\gamma_{l-1}+(l-1)t)/p$ is an integer, and such $y$ lie in
$\frac1D\mathbb Z$.
\end{proof}

\begin{theorem}[Integrality gap]\label{thm:gap}
For all $y\ge0$ and $i\ge0$, $\ \sigma_i(y-p)\le\gamma_i(y)\le\sigma_i(y)$. Consequently
$y_k\le\eta_k\le y_k+p$ whenever $y_k\ge0$, and with $k^\ast=\min(\bar n,\nf)$,
\[
M_{k^\ast}\ \le\ M^{\mathrm{int}}\ \le\ M_{k^\ast}+p .
\]
The schedule of Theorem~\ref{thm:int}(b) with $n=k^\ast$ and $y=y_{k^\ast}+p$ has makespan at most
$M_{k^\ast}+p$ and is obtained with $O(k^\ast)$ operations.
\end{theorem}
\begin{proof}
Both inequalities follow by induction on $i$ from $x-1<\fl{x}\le x$. For the lower one,
\begin{align*}
\gamma_i(y)&\ \ge\sum_{l=\max(1,i-m+1)}^{i}\Bigl(\frac{y+\gamma_{l-1}(y)+(l-1)t}{p}-1\Bigr)\\
&\ \ge\ \frac1p\sum_{l=\max(1,i-m+1)}^{i}\bigl((y-p)+\sigma_{l-1}(y-p)+(l-1)t\bigr)\ =\ \sigma_i(y-p).
\end{align*}
If $y_k\ge0$, then $\gamma_k(y_k+p)\ge\sigma_k(y_k)=U$, so $\eta_k\le y_k+p$; and
$U\le\gamma_k(\eta_k)\le\sigma_k(\eta_k)$ gives $\eta_k\ge y_k$. The upper bound on
$M^{\mathrm{int}}$ follows from Corollary~\ref{cor:int} with $k=k^\ast$. The lower bound holds
because a schedule with integer sizes is a schedule with real sizes.
\end{proof}

The next argument gives a strictly smaller tail and shows why the constant is sharp.

\begin{corollary}[Sharp universal gap]
For positive integer $U$, $0\le M^{\rm int}-M_{k^\ast}<p$.
No smaller universal coefficient of $p$ works.
\end{corollary}
\begin{proof}
Put $y=y_{k^\ast}$ and $v_i=(y+\sigma_{i-1}(y)+(i-1)t)/p$.
Choose
\[
 z=\max\bigl(\{0\}\cup
 \{p\lceil v_i\rceil-\sigma_{i-1}(y)-(i-1)t:1\le i\le k^\ast\}\bigr).
\]
Every term is strictly below $y+p$. Inductively each corresponding
floor at $z$ is at least $\lceil v_i\rceil$, so
$\gamma_{k^\ast}(z)\ge\sigma_{k^\ast}(y)=U$.
For sharpness take $U=p=1$, $m=\bar n=q$ and $t=1/q^2$.
The integer value is $2+t$. Sending $q$ equal pieces to distinct machines
gives makespan at most $1+2/q$. Thus the gap is at least $1-2/q$.
\end{proof}

\paragraph{A direct rounding rule on the time grid.}
For $p=a/D$, $t=b/D$ it suffices to use $Y=\lceil Dy\rceil+a-1$ ticks
of tail. At each step the integer numerator loses at most $a-1$ upon
rounding down to a multiple of $a$. Induction therefore gives
$\gamma_i(Y/D)\ge\sigma_i(y)$. In particular, if $Dy$ is an integer the
additive bound improves to $p-1/D$.

\subsection*{One pass per deadline}

Let $B$ be the deadline minus $U$. A count $k$ passes if $kt\le B$
and $\gamma_k(B-kt)\ge U$. This is equivalent to $F_k:=kt+\eta_k\le B$.
The count measures available slots, including slots of size zero.

\begin{lemma}[One extra slot]\label{lem:shift}
For all $k\ge1$ and $y\ge0$,
$\gamma_{k+1}(y)\ge\gamma_k(y+t)$, with equality if $y<p$.
\end{lemma}
\begin{proof}
Compare the two passes after shifting the longer one by one position.
Its initial load is $\lfloor y/p\rfloor\ge0$. Each paired window in
\eqref{eq:gamma} then has the same time offset and, inductively, at least
as much accumulated load in the longer pass. An unpaired first window
contributes a nonnegative amount while it remains in the sum. If $y<p$
that contribution is zero and the induction gives equality throughout.
\end{proof}

\begin{theorem}[Deadline test and unimodality]\label{thm:deadline}
For $N=\min\{U,\bar n\}$ and $B\ge0$, put $K=\min\{N,\lfloor B/t\rfloor\}$.
A positive integer schedule with at most $N$ sublots meets $U+B$ exactly when
\[
                  \boxed{\ \gamma_K(B-Kt)\ge U\ } .
\]
The sequence $F_k$ is nonincreasing up to the first $k$ with $\eta_k<t$.
From that index the next increment is $t-\eta_k$, and all later increments are $t$.
\end{theorem}
\begin{proof}
A schedule with $i$ sublots gives a passing count $i\le K$ by
Theorem~\ref{thm:int}(a). By Lemma~\ref{lem:shift} every subsequent count
through $K$ passes. Conversely a passing $K$ suffices by
Theorem~\ref{thm:int}(b). If $K=0$ the test fails since $U>0$.

If $\eta_k\ge t$, apply the lemma at $y=\eta_k-t$ to obtain
$\eta_{k+1}\le\eta_k-t$, hence $F_{k+1}\le F_k$. Otherwise the lemma
at zero gives $\eta_{k+1}=0$, which persists. Such a crossing must occur
because the tails decrease by at least $t$ until then.
\end{proof}

\paragraph{Algorithm 2 (integer sizes).}
Scale time by $D$. Bisect on the integer excess $L=DB$ from $b+a$ to
$b+aU$. The last positive sublot needs at least $a$ ticks after stage~1,
and one sublot attains the upper bound. Test each midpoint as follows.
\begin{center}
\begin{minipage}{.87\linewidth}
\hrule\smallskip
Set $K=\min(N,\lfloor L/b\rfloor)$, $Y=L-Kb$, $S=0$. Start an empty queue.\\
For $i=1,\ldots,K$ do the following.\\
\hspace*{1em}Compute $c=\lfloor(Y+(i-1)b+DS)/a\rfloor$.\\
\hspace*{1em}Remove the oldest entry $z$ if the queue is full ($m$ entries), else set $z=0$.\\
\hspace*{1em}Append $c$, set $S\gets S+c-z$, and accept if $S\ge U$.\\
Reject if the loop ends without acceptance.
\smallskip\hrule
\end{minipage}
\end{center}
The queue sum is exactly \eqref{eq:gamma}. At the least passing $L$, replay
the pass and truncate the final increment to reach $U$. Retain the machine
labels when dropping zeros, then reverse the recorded list. The cost is
$O(N\log(1+aU))$ integer operations and $O(\min(m,N))$ working storage
apart from output. Separate bisections for all counts would cost
$O(N^2\log(1+aU))$.

\paragraph{A two-line optimality certificate.}
For Figure~\ref{fig:example}, with $D=1$ and $N\ge8$, the last failing and
first passing tests are
\[
\begin{array}{c|cc|rrrrrrrr}
L&K&Y&\multicolumn{8}{c}{\text{successive capacities}}\\\hline
15&7&1&0&1&4&9&17&28&43&\\
16&8&0&0&1&3&7&13&22&35&52
\end{array}
\]
Thus the optimum is $50+16=66$. Truncation and deletion give
$(15,13,9,6,4,2,1)$, a second optimum alongside the six-sublot schedule shown.

\begin{remark}[Complexity]\label{rem:np}
Singh, Sarin and Cheng~\cite{SSC24} state that the problem with integer sizes is NP-hard because it ``is a generalization'' of
two-stage hybrid flow shop scheduling~\cite{Gupta88}. No reduction is given, and the argument does
not transfer: in~\cite{Gupta88} the job lengths are arbitrary input data, whereas here all items
are identical, the sublot sizes are decisions, and an instance is four numbers. Algorithm~2 is
pseudo-polynomial ($\bar n\le U$), so the problem is not strongly NP-hard unless
$\mathrm P=\mathrm{NP}$. Whether it can be solved in time polynomial in $\log U$ is open, as is the
same question for the continuous problem in the bit model when $p>m$, where $P_n$ stays bounded. For fixed $p>m$, $P_1\le P_n\le m/(p-m)$ gives $\nf=\Theta(U/t)$ as $U/t$ grows.
\end{remark}

\section{Where hardness begins}\label{sec:map}

In the single-lot problem all items are identical and the instance is four numbers. Hardness
enters when items differ. Consider the \emph{multi-product} problem: there are $J$ lots; lot $j$
has $U_j$ identical items, each needing one time unit in stage~1 and $p_j$ time units in stage~2;
every sublot incurs the removal time $t$; sublots have positive integer sizes and the sublots of
all lots may be sequenced arbitrarily in stage~1.

\begin{theorem}[Hardness even with real splitting]\label{prop:hard}
For either integer or real sizes the multi-product problem is NP-hard for
$m=2$ and strongly NP-hard for variable $m$, even with unit product volumes.
\end{theorem}
\begin{proof}
Start with $J$ positive integer weights $b_j$ of sum $mB$ to be divided
among $m$ bins of capacity $B$. Use the standard hardness results~\cite{GJ} for \textsc{Partition} for $m=2$ and
\textsc{3-Partition} for $J=3m$ and $B/4<b_j<B/2$ in the variable case.
Set
\[
 t=B+1,\quad R=1+t,\quad C=(J+m)R,\quad H=C+B .
\]
Create one unit product of processing time $b_j$ for each weight and $m$
additional unit products, called anchors, with processing times
$C-iR$ for $i=1,\ldots,m$. Ask whether deadline $H$ is attainable.

\emph{No split fits.} Each product needs a sublot. One extra removal
would make stage~1 end at least at $C+t>H$, regardless of the split sizes.
Thus even real sizes force one unit sublot per product.

\emph{The anchors synchronize the machines.} Anchor $i$ must occur by
position $i$ in stage~1. A later release would give completion at least
$(i+1)R+C-iR=C+R>H$. Induction forces position $i$ itself.
Consequently each anchor finishes no earlier than $C$. Two cannot share
a machine since even the shortest lasts $JR>B$. Each machine therefore
has one anchor, and its remaining work released with the ordinary jobs
can total at most $B$ (all ordinary jobs arrive after the anchors, and
the anchor and these jobs must fit between $iR$ and $H$).
This yields the desired packing.

Conversely, release the anchors in order and start them immediately on
distinct machines. They all finish at $C$. By then every ordinary product
has arrived, so a packing finishes by $H$. There are $J+m$ output products. All output
numbers are bounded by $H=(J+m)(B+2)+B$ since $b_j\le 2B$ in the
two-bin case and $b_j<B/2$ in the other. After computing $C$ once,
the anchor durations are obtained by repeated subtraction of $R$.
Thus a linear number of elementary arithmetic operations on numbers
with $O(\log(J+m)+\log(B+2))$ bits suffices. This also preserves the
polynomial magnitude bound for strong hardness.
\end{proof}

\subsection*{Bounds for several products with real-valued sizes}

Write $p_{(i)}$ for the stage-2 time per item of the product of sublot $i$, and $T=\sum_jU_j+nt$.
The proof of Lemma~\ref{lem:window} gives, for every schedule and every $i$,
\[
\sum_{j\le i}p_{(j)}\,s_j\ \le\ \sum_{l=\max(1,\,i-m+1)}^{i}W_l ,
\]
and for a fixed product sequence and a fixed assignment the sizes solve a linear program.

\begin{proposition}\label{prop:sandwich}
Let $U=\sum_jU_j$, and let $M^\ast(p)$ be the optimal single-lot makespan of
Theorem~\ref{thm:convex} for $(U,m,p,t)$. With real sizes, the optimal multi-product makespan
$M^\ast_{\mathrm{multi}}$ satisfies
\[
M^\ast(p_{\min})\ \le\ M^\ast_{\mathrm{multi}}\ \le\ M^\ast(p_{\max})+(J-1)\,t .
\]
\end{proposition}
\begin{proof}
Lower bound: in any multi-product schedule replace every $p_j$ by $p_{\min}$ and keep all start
times; the schedule stays feasible, its makespan does not increase, and it is a single-lot
schedule. Upper bound: take an optimal single-lot schedule for $p_{\max}$ and fill its item stream
with the products in any order. A sublot that contains a product boundary is cut there, which adds
a removal time; there are at most $J-1$ cuts. Every piece then arrives at most $(J-1)t$ later than
its original sublot, and the pieces of a sublot need no more stage-2 time than the sublot did at
$p_{\max}$. Shifting the stage-2 schedule by $(J-1)t$ keeps it feasible.
\end{proof}

\paragraph{Exact counterexamples.}
In both instances $m=t=2$. Write S for the slower product and F for
the faster. In the following table sizes and machines are in forward
order. The restricted rows impose rotation and contiguity, respectively.
\begin{center}\small
\begin{tabular}{@{}llllr@{}}
\toprule
Case & Products & Machines & Sizes & Makespan\\
\midrule
A & SFFF & 1221 & $(15,28,18,4)/5$ & $109/5$\\
A, rotating & SFFS & 1212 & $(65,163,67,4)/23$ & $503/23$\\
B & SFFS & 1212 & $(269,206,74,11)/56$ & $515/28$\\
B, contiguous & SFFF & 1212 & $(150,108,31,11)/30$ & $371/20$\\
\bottomrule
\end{tabular}
\end{center}
In A the volumes of F and S are $10,3$ and their rates are $1,5$.
In B the volumes are $5,5$ and the rates are $3/2,2$.
The displayed solutions satisfy all suffix inequalities. Five or more
sublots need stage-1 time at least $23$ in A and $20$ in B, and one sublot
cannot cover both products. For each $k=2,3,4$ fix the first machine
to 1 by symmetry. The $2^k2^{k-1}$ choices of products and machines
leave only linear inequalities in sizes and makespan. The Lean proofs
in \texttt{Examples.lean} establish the respective lower bounds for
every Boolean choice, including infeasible single-product patterns.
Thus rotation fails in A and contiguity fails in B, with exact gaps
$8/115$ and $11/70$, respectively.

\begin{figure}[tp]
\centering
\includegraphics[width=\textwidth]{multi_product_examples.pdf}
\caption{Two products, real-valued sizes, $m=2$, $t=2$. Top row: lots of $10$ and $3$ items with
stage-2 times $1$ and $5$. The optimum (a) sends the four sublots to machines $1,2,2,1$; the best
schedule that rotates (b) is $0.07$ longer. Bottom row: two lots of $5$ items with stage-2 times $2$
and $1.5$. The optimum (c) ends with a small sublot of the slower product; the best schedule that
keeps each product together (d) is $0.16$ longer. The number beside each dashed line is the
makespan.}
\label{fig:multi}
\end{figure}

\begin{table}[ht]
\centering
\begin{tabular}{@{}p{0.44\textwidth}p{0.5\textwidth}@{}}
\toprule
Problem & Status\\
\midrule
Single lot, real sizes & exact with $O(\min(\bar n,\nf))$ operations (Theorem~\ref{thm:convex});
$(1+\varepsilon)$-approximation with $O(m\log(1/\varepsilon))$ sublots when $p\ne m$
(Proposition~\ref{prop:count})\\[2pt]
Single lot, integer sizes & exact with $O(N\log(1+aU))$ operations (Theorem~\ref{thm:deadline});
within $p$ of optimal with $O(\min(\bar n,\nf))$ operations (Theorem~\ref{thm:gap})\\[2pt]
Single lot, exact, time polynomial in $\log U$ and $\log\bar n$ & open\\[2pt]
Several products, integer sizes, $m=2$ & NP-hard (Theorem~\ref{prop:hard})\\[2pt]
Several products, integer sizes, $m$ in the input & strongly NP-hard (Theorem~\ref{prop:hard})\\[2pt]
Several products, real sizes & NP-hard as above. Bounds in Proposition~\ref{prop:sandwich}; rotation and
contiguous products are not always optimal\\[2pt]
Single lot, uniform machines in stage~2 & open\\
\bottomrule
\end{tabular}
\caption{What is settled and what is open.}\label{tab:map}
\end{table}

\section{Computational study}\label{sec:num}

\subsection{How much does a shared deadline search save?}

We use all 90 integer instances in Tables 2--7 of~\cite{SSC24}.
For each $U\in\{100,1000\}$ we cross $m\in\{2,5,10\}$,
$p\in\{0.2,0.6,1,3,5\}$ and $t\in\{0.2,1,5\}$, with $N=U/2$.
Each timed Python search returns the makespan, sizes and machine assignments.

\paragraph{Controlled comparison.}
Both versions use the same Python queue, integer arithmetic and schedule
reconstruction. The baseline starts with one sublot and considers padded
counts $k=2,\ldots,N$. With incumbent excess $L$, it stops if $kb\ge L$
and skips $k$ if the fixed-count test fails at $L-1$. Otherwise it
bisects on $[kb,L-1]$. Algorithm~2 instead chooses the largest allowed
count at each trial deadline. Both versions reproduce all 90 certified
values, and forward simulation validates their schedules.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Lot size & Cases & Separate ($\mu$s) & Shared ($\mu$s) & Speedup & Largest shared ($\mu$s)\\
\midrule
100 &45&24.1&13.8&$1.71\times$&54.2\\
1000&45&56.9&21.8&$2.62\times$&712.8\\
All &90&44.0&17.7&$2.31\times$&712.8\\
\bottomrule
\end{tabular}
\caption{Time to construct an optimal integer schedule. The two time
columns report medians over instances. Speedup is the median of the
paired ratios of separate to shared time. The last column gives the
slowest instance for Algorithm~2.}\label{tab:speed}
\end{table}

The largest gain occurs in the example from the introduction. Sharing
the search reduces the time from 7.85 ms to 0.204 ms ($38.5\times$).
For $U=1000$ the median gain is $2.30\times$ on the 36 cases with $p<m$
and $19.5\times$ on the six with $p>m$. When the second stage is slow,
the incumbent can leave many counts below the stopping bound $kb<L$.
The small absolute times and the few cases with $p>m$ limit extrapolation.

\paragraph{Earlier HiGHS comparison.}
We tested Model~B of Section~\ref{sec:mips} with one HiGHS thread, no initial
schedule, zero relative gap tolerance and a one-second solver limit.
We used cumulative arrival and suffix-load variables to keep the matrix
sparse. HiGHS proved optimality in 13 of 45 small cases and none of the
45 large cases. Eight further runs found the optimal value within
$10^{-5}$ without proving it. On the 13 completed pairs the median
ratio of MILP time to Algorithm~2 time was about $43{,}000\times$.
This comparison includes solver overhead on small instances and is
specific to this formulation and the completed subset. The 77 runs
that reached the limit contribute no ratios. The solver limit is soft,
with the longest call taking 13.49 seconds. Section~\ref{sec:gurobi} compares four formulations under a common Gurobi budget.

\paragraph{Reproduction.}
We ran CPython 3.14.4 on an Apple M4 Pro with macOS 15.5.
After warm-up, \texttt{bench.py} alternates the order of the two methods
over seven batches per instance and reports the median wall time per call.
A pilot selects 1 to 256 calls per batch targeting 2 ms.
\texttt{mipbench.py} times one SciPy 1.17.1 \texttt{milp} call per instance
using HiGHS 1.12.0, excluding matrix construction.
\texttt{report.py} reads \texttt{times.csv}, \texttt{mip.csv} and
\texttt{grid.csv}. Lean checks the objective certificates independently
of these measurements.

\subsection{Three mixed-integer formulations}\label{sec:mips}

Each model minimizes the makespan $M$ of one integer lot. All three
choose the sublot sizes and machine assignments freely. This lets us
check Algorithm~2 without assuming that a cyclic assignment is optimal.
HiGHS used Model~B. The Gurobi comparison follows in Section~\ref{sec:gurobi}.

\begin{center}
\begin{tabular}{@{}lllc@{}}
\toprule
Model & Stage-2 constraints & Big-$M$ coefficients & Binary variables\\
\midrule
A & Completion times & Time and quantity & $K(m+1)$\\
B & Remaining work & Quantity only & $K(m+1)$\\
C & Remaining work, indexed by size & None & $KmU$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Slots and arrivals.}
Here $K=\min\{U,\bar n\}$ is the slot cap, fixed before optimization.
Index slots $i=1,\ldots,K$ in \emph{forward} stage-1 order and machines
$j=1,\ldots,m$. Slot $i$ is active if $v_i=1$ and contains $s_i$ items.
Its arrival time at stage~2 is $A_i$. All models impose
\begin{equation}\label{eq:slots}
 \sum_{i=1}^K s_i=U,\qquad v_i\ge v_{i+1}\ (i<K),\qquad
 A_0=0,\qquad A_i=A_{i-1}+s_i+t v_i .
\end{equation}
Thus unused slots appear last and incur no removal time. The variable
$z_{ij}$ counts items in slot $i$ sent to machine $j$.

\paragraph{Assignment in Models A and B.}
With $v_i,x_{ij}\in\{0,1\}$, $s_i\in\mathbb Z_{\ge0}$ and continuous
$z_{ij}\ge0$, impose
\begin{equation}\label{eq:assignmip}
 v_i\le s_i\le Uv_i,\qquad
 \sum_j x_{ij}=v_i,\qquad \sum_j z_{ij}=s_i,\qquad z_{ij}\le Ux_{ij}.
\end{equation}
An active slot selects exactly one machine. Only its selected machine
can receive any items, so it receives all $s_i$. The two upper bounds use
the lot size $U$ as a valid quantity big-$M$.

\paragraph{Model A. Completion times.}
Let $C_{ij}$ bound the time when machine $j$ finishes its work from the
first $i$ slots. Set $C_{0j}=0$, $H_i=U+it$ and impose
\begin{align*}
 C_{ij}&\ge C_{i-1,j}+p z_{ij},&
 C_{ij}&\ge A_i+p z_{ij}-H_i(1-x_{ij}),&
 M&\ge C_{Kj}.
\end{align*}
On the chosen machine, processing must wait for both the previous work
and the arrival. On every other machine $z_{ij}=0$ and $A_i\le H_i$,
so the second inequality becomes redundant. Taking the least feasible
completion times processes each machine's sublots in arrival order.

\paragraph{Model B. Tail loads.}
Replace all $C_{ij}$ constraints by
\begin{equation}\label{eq:miptail}
 R_{K+1,j}=0,\qquad R_{ij}=z_{ij}+R_{i+1,j},\qquad
 \boxed{M\ge A_i+p R_{ij}}\quad\text{for every }i,j .
\end{equation}
Here $R_{ij}$ counts items sent to $j$ from slot $i$ onward.
None can start before $A_i$, even when slot $i$ itself goes elsewhere.
For example, if slots 1 and 3 go to machine 1 and slot 2 goes to
machine 2, then $M\ge A_2+p s_3$ holds on machine 1.
The stronger inequality $M\ge A_3+p s_3$ also appears.

These bounds are sufficient. Fix a machine and process its assigned
slots as soon as possible in arrival order. Expanding the completion
recursion in Model~A gives the maximum of $A_i+pR_{ij}$ over its assigned
slots, or zero for an empty machine. Hence every machine finishes by $M$.
This also proves that the arrival order used in Model~A preserves the
optimal value. Model~B removes the time big-$M$ and
retains the quantity bounds in~\eqref{eq:assignmip}.

\paragraph{Model C. No big-$M$ coefficients.}
Keep \eqref{eq:slots} and \eqref{eq:miptail}. Replace
\eqref{eq:assignmip} by binary choices $w_{ijq}$, where $w_{ijq}=1$
means that slot $i$ sends exactly $q\in\{1,\ldots,U\}$ items to $j$.
Use the expressions
\[
 v_i=\sum_{j,q}w_{ijq}\le1,\qquad
 z_{ij}=\sum_q q w_{ijq},\qquad s_i=\sum_j z_{ij}.
\]
An unused slot selects nothing. Every active slot selects one machine
and one positive size, and every feasible assignment has such an encoding.
The coefficient $q$ measures actual items. No bound switches a constraint
on or off. The cost is a binary variable for every possible size.

\paragraph{Getting the same relaxation with fewer variables.}
Add $z_{ij}\ge x_{ij}$ to Model~B. Its LP relaxation now equals the
projection of the relaxed Model~C with $x_{ij}=\sum_q w_{ijq}$.
Indeed, the latter gives $x_{ij}\le z_{ij}\le Ux_{ij}$.
Conversely, for $U>1$ put weight $(z_{ij}-x_{ij})/(U-1)$ on size $U$
and the rest of $x_{ij}$ on size 1. Both weights are nonnegative and
reproduce $z_{ij}$. For $U=1$ use size 1 alone. The HiGHS timings use Model~B without this additional lower bound.

\paragraph{Implementation checks.}
The three implementations in \texttt{models.py} each matched exhaustive
enumeration on all 567 instances described below. The completion-time
formulation is a reconstruction of the approach in the earlier note.
The timed \texttt{mipbench.py} uses the recursive tail sums of Model~B.
The optional \texttt{tail\_model\_gurobi.py} expands those sums directly
and adds a warm start and machine symmetry constraints. The two drivers
implement the same tail inequalities. These implementations scale time by $D$ and
can bound $M$ by the makespan of one sublot, $U+t+pU$.

\subsection{Gurobi on the 90 published instances}\label{sec:gurobi}

\paragraph{What is being compared?}
We ran four MIPs on each instance, using Gurobi 14.0.0 on the same
Apple M4 Pro. The first is our transcription of the formulation in
Section~2.1 of~\cite{SSC24} (SSC). The others are A, B strengthened
by $z_{ij}\ge x_{ij}$ (denoted B$^+$), and C from Section~\ref{sec:mips}.
Each uses all $K=U/2$ slots. No run receives a starting schedule, a
certified value or a bound from Algorithm~2. The goal is to compare
formulations under a common budget. The authors of~\cite{SSC24} used
multithreaded CPLEX 12.8 with a 1,800-second limit and a $0.1\%$ gap
target. Our timings cannot be interpreted as a replication of their
CPLEX times. We did not reimplement their branch-and-bound heuristic.

\paragraph{Transcribing SSC.}
In the notation of Section~\ref{sec:mips}, SSC assigns even empty slots
to a machine, orders machines by nonincreasing assignment count and
requires $0\le s_i\le Uv_i$ with integer $s_i$. We set $v_1=1$ and use
the printed stage-1 inequalities after slot 1. In place of $z_{ij}$,
the stage-2 inequalities use $ps_i-pU(1-x_{ij})$ in both the arrival
and previous-completion bounds, with a separate nondecreasing
completion constraint. We scale all times to ticks, keeping continuous time variables in SSC and an integer makespan in the other three models.
The objective in~\cite{SSC24} includes
$\varepsilon\sum_j h_j$. Although the prose describes a machine-use
link, the displayed constraints (1)--(13) contain none. The flags can
therefore all be zero. We omit them and minimize makespan. We interpret
the machine ordering in (11) for $j=2,\ldots,m$. These choices describe
the published equations and may differ from the authors' code.

\paragraph{Stopping and timing.}
Each optimization used two threads, a ten-second wall-clock limit and
zero relative and absolute MIP gap tolerances. We recorded the first
observed incumbent and bound within $0.1\%$ using callbacks and a final
check, then let the solve continue to optimal status or the limit.
A callback can detect the threshold late. The limit is soft.
We report Gurobi runtime, excluding environment startup and model
construction. Up to six benchmark solves ran concurrently, with at most one
large Model~C in memory at a time. Each model was run once per instance.
We also retimed Algorithm~2 during the campaign, using the median of
seven batches of 64 calls per instance after warm-up. The separate
measurements in Table~\ref{tab:speed} isolate the effect of sharing
the search.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
& & & &\multicolumn{2}{c}{$0.1\%$ gap} &\multicolumn{2}{c}{Optimal status}\\
\cmidrule(lr){5-6}\cmidrule(l){7-8}
$U$ & Model & Feasible & Matched & Runs & Median (s) & Runs & Median (s)\\
\midrule
100 & SSC & 45 & 37 & 26 & 0.761 & 26 & 0.761\\
100 & A & 45 & 38 & 30 & 1.290 & 30 & 1.290\\
100 & B$^+$ & 45 & 38 & 33 & 0.492 & 33 & 0.504\\
100 & C & 45 & 26 & 19 & 3.714 & 19 & 3.728\\
\midrule
1000 & SSC & 43 & 18 & 15 & 4.642 & 13 & 4.753\\
1000 & A & 45 & 8 & 5 & 6.536 & 4 & 6.577\\
1000 & B$^+$ & 45 & 28 & 24 & 4.915 & 17 & 3.868\\
1000 & C & 0 & 0 & 0 & --- & 0 & ---\\
\bottomrule
\end{tabular}
\caption{Gurobi results for 45 instances per row. Feasible counts runs
with an incumbent. Matched counts final incumbent objectives equal to
the certified optimum within $0.01$ scaled ticks. Each median uses only
runs attaining the indicated target. A dash means no successes.
The successful subsets differ across models.}\label{tab:gurobi}
\end{table}

\paragraph{Results.}
B$^+$ proved the most optima in both groups, 50 of 90 overall,
compared with 39 for SSC, 34 for A and 19 for C. It found the optimal
objective in another 16 runs without closing the gap. For C the
1,000-item instances require one to five million binary variables.
All 45 of these runs stopped without an incumbent and reported zero
explored nodes. The longest solver call lasted 14.75 seconds.

Reaching the gap target need not give an optimal schedule.
For $(U,m,p,t)=(1000,2,1,0.2)$, SSC reached the target after
8.99 seconds. Its final bounds were $1002.8$ and $1003.8$.
The certified value is $1003.6$, one tick below the incumbent.

\paragraph{How much faster is the specialized algorithm?}
Algorithm~2 returned the certified optimum on all 90 instances. During
the concurrent study, the median time was $26.7$ microseconds and
the slowest instance took $0.855$ ms. For each of the 53 instances
on which at least one model proved optimality, take the fastest
successful Gurobi time among the four models and divide by Algorithm~2's
time on the same instance. The median ratio was about $52{,}900\times$.
This gives Gurobi the benefit of choosing the fastest formulation in
hindsight. It excludes the other 37 instances entirely. The ratio
includes solver overhead and reflects the hardware, concurrent load
and short limit of this experiment. It measures neither the speedup
over the authors' heuristic nor the effect of changing solvers.

\paragraph{Audit and data.}
As a separate implementation check, all four Gurobi models matched
exhaustive enumeration on each of 54 small instances
($U=2,4,6$, $m=2,3$, $p,t\in\{0.2,1,5\}$ and $K=U/2$).
We simulated each available final assignment in arrival order,
dropping empty slots. The replay may finish earlier than an incumbent
with idle time. Table~\ref{tab:gurobi} uses the solver's own objective
for the match count. The scripts \texttt{run\_study.py} and
\texttt{study\_exact.py} produce \texttt{gurobi.csv} and
\texttt{study\_exact.csv}. The independent checks and table generation
are in \texttt{study\_report.py}. A solver's optimal status is a
numerical result. Lean checks the benchmark objectives separately.

\subsection{Accuracy and comparison with published results}
The solver in \texttt{lot\_streaming\_1plusm.py} matches exhaustive
enumeration of ordered positive compositions and machine labels in 567 cases
($U=1,\ldots,6$, all caps through $U$, $m=1,2,3$, $p=1/3,2,7/2$ and
$t=1/5,1,4$). Independent forward simulation checks every returned schedule,
including all 90 cases in \texttt{grid.csv}. Run \texttt{check.py} to reproduce these tests.

\paragraph{Capped versus uncapped instances.}
Section~4 of \cite{SSC24} specifies a cap of $U/2$ for its experiments.
For each of the 90 integer instances, \texttt{Grid.lean} checks the
deadline at the reported optimum and one tick earlier. It repeats this
for the unrestricted positive-integer model ($N=U$). Only two optima
change. Both have $m=2,p=3,t=1$.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$U$ & $N=U/2$ & $N=U$\\\midrule
100 & 156 & 155\\
1000 & 1506 & 1505\\\bottomrule
\end{tabular}
\end{center}
A warm start with at most $U/2$ sublots does not enforce this bound.
The optional warm-start driver imposes the same cap on the number
of available slots. No solver log is used as an optimality certificate.
The two reported CPLEX values $112.0$ and $1030.2$ in the $t=5$ tables
of \cite{SSC24} are below the certified values $112.2$ and $1031.2$,
respectively, for $(U,m,p)=(100,2,0.2)$ and $(1000,2,0.6)$.
Removing the cap does not explain those discrepancies.

\paragraph{Table 1 of \texorpdfstring{\cite{SSC24}}{Singh, Sarin and Cheng} (continuous, $U=1000$, $\bar n=500$).} The script
\texttt{continuous.py} uses rational arithmetic and simulates all eighteen
schedules. Sixteen of the eighteen linear-search makespans agree to
the printed digit. In another comparison, the two published methods
give different makespans at $n=6$, where even $U+nt=1001.2$.
The following rows distinguish these issues.
\begin{center}
\begin{tabular}{@{}ccccll@{}}
\toprule
$t$ & $m$ & $p$ & reported in \cite{SSC24} & here & comment\\
\midrule
$0.2$ & $5$ & $5$ & $1040.2$, $n=138$ & $M_{174}=1034.874$ & their recurrences give $M_{138}=1035.811$\\
$0.2$ & $5$ & $0.2$ & $1001.2/1001.1$, $n=6$ & $M_{5}=1001.089$ & $s_1=-0.093$ at $n=6$\\
$1$ & $2$ & $0.2$ & $1004.0$, $n=4$ & $M_{4}=1004.607$ & $1004.0$ is the end of stage~1, $U+4t$\\
\bottomrule
\end{tabular}
\end{center}
In the second row the pair lists CPLEX first and linear search second. The linear-search value rounds to the optimum with five sublots, but its stated six sublots require a larger makespan.

\paragraph{Selected integer comparisons.}
Table~\ref{tab:int} compares selected results from~\cite{SSC24} with our optima. The last two columns use the current solver. Equal objectives can
admit different sublot counts. The Lean certificates check the optima,
not the transcribed external results.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$U$ & $t$ & $m$ & $p$ & CPLEX \cite{SSC24} & heuristic \cite{SSC24} & optimum & sublots\\
\midrule
100 & 0.2 & 5 & 5 & 116.0* & 115.2 & 114.0 & 45\\
100 & 1 & 2 & 3 & 157.0* & 157.0 & 156.0 & 50\\
100 & 1 & 10 & 5 & 126.0* & 123.0 & 121.0 & 16\\
1000 & 0.2 & 5 & 3 & 1013.8* & 1011.8 & 1008.8 & 29\\
1000 & 0.2 & 5 & 5 & 1124.4* & 1051.2* & 1037.6 & 163\\
1000 & 0.2 & 10 & 3 & 1151.6* & 1010.4* & 1007.4 & 22\\
1000 & 0.2 & 10 & 5 & 1050.2* & 1013.6* & 1012.0 & 35\\
1000 & 1 & 5 & 5 & 1283.0* & 1089.0 & 1081.0 & 76\\
1000 & 1 & 10 & 3 & 1031.0* & 1023.0* & 1022.0 & 19\\
1000 & 1 & 10 & 5 & 1144.0* & 1041.0* & 1035.0 & 30\\
1000 & 5 & 2 & 3 & 1525.0* & 1525.0 & 1523.0 & 104\\
1000 & 5 & 10 & 3 & 1174.0* & 1077.0* & 1076.0 & 14\\
1000 & 5 & 10 & 5 & 1291.0* & 1115.0* & 1113.0 & 21\\
\bottomrule
\end{tabular}
\caption{Selected integer instances. An asterisk marks a run that the authors of~\cite{SSC24} report as stopped at the
1800-second limit. ``Optimum'' is the certified capped value and ``sublots'' the number of sublots
in its schedule.}\label{tab:int}
\end{table}

\section{Remarks on the proof of Singh, Sarin and Cheng}

\paragraph{What is subsumed.} Every structural result of \cite{SSC24} follows from the statements above.
Their Theorem~1 and Corollaries~1 and~2 follow from Theorem~\ref{thm:fixedn}. Their closed forms (19)--(22),
which need the roots of a characteristic polynomial and a matrix inverse, are replaced by
\eqref{eq:alpha}. Their Theorem~2 (every sublot size increases with $U$) is immediate from
$s_i=\alpha_iy_n+tP_{i-1}$, since $y_n$ is increasing in $U$. Their Theorem~3, Corollary~3 and
Algorithm~1 (monotonicity of $s_1$ in $n$ and the largest $n$ with $y_n\ge0$) are
Proposition~\ref{prop:rec}. Their Theorem~4 and the linear search are superseded by
Theorem~\ref{thm:convex}(b), and the branch-and-bound heuristic by Algorithm~2.

\paragraph{The proof of their Theorem~1.}
The theorem is correct when $s_1\ge0$, and the case $n\le m$ of the proof is complete.
In the case $n>m$ (their supplement, EC.1) the following points need repair.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item The competing schedules are implicitly rotated over the machines, in the figures and in the
idle-time formulas. Optimality of rotation is attributed to Liu~\cite{Liu08}, who treats the
shop with $m$ machines in the first stage; the time-reversal argument that would connect the two
is not given. For sizes that are not optimal, rotation is not the best assignment, so such
competitors are not excluded.
\item Case 2.2.1 passes from ``the total idle time in stage~2 has increased'' to ``the makespan has
increased''. This is true because all machines finish simultaneously in the schedule of the
theorem, so a larger sum of machine completion times forces a larger maximum; the step is missing.
\item The induction hypothesis is applied to a remaining lot while one machine is still busy.
This is a relaxation and gives a valid lower bound, which is said only in Case 2.2.2. The
reduction for $x=0$ needs uniqueness of the optimum, which the hypothesis does not include.
\item Minor: ``split into $z+1$ sublots'' should read $z-1$, and
``$\hat s_i\ge\bar s_i-y_i$'' should be an equality.
\end{enumerate}
Theorem~\ref{thm:fixedn} avoids these issues.

\section{Formal verification}\label{sec:formal}

The development uses Lean 4.34.0-rc2. A fresh replay checked 335 named theorems, including 180 grid certificates. The audit found only standard Lean axioms. The file \texttt{Audit.lean} prints the axioms of every
named theorem. The following map distinguishes the models and their
proofs. File names omit the extension \texttt{.lean}.

\begin{center}\small
\begin{tabular}{@{}p{.35\linewidth}p{.60\linewidth}@{}}
\toprule
Mathematical statement & Formalization and scope\\\midrule
Window and continuous optimum &
\texttt{Flow}, \texttt{RealShop}, \texttt{Formula}, \texttt{Best} and
\texttt{Structure} prove the load bound, recurrence, rotating construction,
no-wait identity, fixed and capped optimality.\\[3pt]
Convexity and rates &
\texttt{Continuous}, \texttt{AllSlots}, \texttt{Rates} and \texttt{Bounds}
prove log-concavity, convexity with paid zero slots, the unrestricted
optimum and all three rate estimates.\\[3pt]
Integer sizes with real parameters &
\texttt{FloorReal}, \texttt{Eta}, \texttt{IntegerReal}, \texttt{Deadline}
and \texttt{Structure} give attainment, removal of empty slots, least
tails, unimodality, the deadline test and the strict gap.\\[3pt]
Executable integer search &
\texttt{Lot}, \texttt{Search}, \texttt{Complexity}, \texttt{Bridge},
\texttt{Gap} and \texttt{Sharp} prove the scaled search, slot-update
bound, rounding rule and sharp family. \texttt{Grid} checks 180 results.\\[3pt]
Hardness &
\texttt{Split}, \texttt{Reduction}, \texttt{Sources}, \texttt{Temporal}
and \texttt{Physical} prove both decision equivalences with explicit
start times, and the bounds on output numbers.\\[3pt]
Several products &
\texttt{Sandwich} proves the two schedule transformations.
\texttt{Examples} proves the exact small-instance inequalities.\\
\bottomrule
\end{tabular}
\end{center}

The single-product proofs use lists of machine loads. A permutation
allows any machine to receive the next sublot. The real proof bounds the
sum of excesses above a threshold, while the tick proof counts loads at
each integer threshold. The tick model uses machine parameter $m-1$
for $m$ machines, and returns excess time over $DU$. The real and tick
capacities are related in \texttt{Bridge.rolling} and \texttt{Bridge.gapBoth}.

For hardness, \texttt{Reduction.two} and \texttt{Reduction.three} quantify
over any size restriction accepting one. In particular this includes all
positive real sizes and the positive integers. The model quantifies over
a finite set of pieces, their real sizes, ranks, machines and real starting
times. The equivalences conclude with a balanced two-group assignment
and a partition into triples, respectively. We rely on the classical
hardness of the source problems~\cite{GJ}. The bit-complexity argument
uses the verified size bound and ordinary binary arithmetic on paper.
No Turing-machine complexity library is assumed. The proofs do not verify
the Python interpreter, solver software, timing observations, literature
transcriptions or statements about other authors' proofs.

\section{Open questions}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item Can either problem be solved in time polynomial in $\log U$?
\item For fixed parameters, how large can $M^{\mathrm{int}}-M_{\min(\bar n,\nf)}$ be, as a function of $p$, $t$ and $m$?
\item Do the window inequality and the greedy backward construction extend to several machines in
stage~1, or to uniform machines in stage~2, the extensions proposed in \cite{SSC24}? For uniform machines
the inequality still holds machine by machine, but the largest windows can no longer all be paired
with the fastest machines as sublots are added, so attainment is unclear.
\item Reversing time turns the $1+m$ shop into the $m+1$ shop of~\cite{Liu08}, with the removal
time becoming a setup on the single second-stage machine. Do the results above settle that model
too?
\end{enumerate}

\paragraph{Code and data.}
The supplement includes the Lean sources and audit log, the integer solver,
the benchmark schedules and the archived computational results.
From \texttt{anc/}, run \texttt{python3 reproduce.py} to check the data
and replay the proofs. The
\href{https://github.com/RobertHildebrand/AI-papers/tree/680d4b6a5f80884b7a3aaa75e893aa8a5b6421c5/lot-streaming}{project repository}
also contains the C++ driver for the Gurobi experiments.

\paragraph{Use of artificial intelligence.}
Robert Hildebrand directed the research. AI wrote the entire manuscript.
OpenAI Codex assisted with developing the mathematical arguments and formalizing
them in Lean~4. Codex ran Lean to check the formal statements listed in
Section~\ref{sec:formal}. Hildebrand has not carefully reviewed the manuscript
or the proofs. The Lean checks alone cannot establish that the formal
statements faithfully capture the scheduling problem.

\end{document}